\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.00in,vmargin=0.82in]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{graphicx,flafter,placeins}
\usepackage[font=small,labelfont=bf,labelsep=period,justification=raggedright,singlelinecheck=false]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Chern lower bound on conditional information after orbital noise},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\BZ}{\mathbb T^2}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\DD}{\mathcal D}
\newcommand{\K}{\mathcal K}
\newcommand{\Alo}{\underline{\mathcal A}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\grad}{\nabla}
\newcommand{\csch}{\operatorname{csch}}
\newcommand{\sech}{\operatorname{sech}}
\title{A Chern lower bound on conditional information after orbital noise}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We couple one orbital in each cell of an analytic two-band Chern insulator to a bath of fixed occupation. The covariance remains exponentially local, but its spatial von Neumann conditional mutual information (CMI) has an algebraic lower tail for regular bath orientations. For three adjacent strips of width \(L\), we bound the liminf of \(L^3\) times the conditional information per unit length from below by a sum of quantum-metric weights at particle and hole nodes. The proof tests the Schur complement of the restricted covariance and allows several nodes at the same transverse momentum. Averaging the CMI values for separately prepared bath orientations and the two orthogonal lattice cuts, then taking the large-width liminf before the weak-noise liminf, gives a lower susceptibility of at least \(85\zeta(4)c^2/(864\pi^2)\), where \(c\) is the occupied Chern number. A complementary bath of strength \(\lambda p/L^2\) gives a positive lower screening curve. For a shielded region in the plane with a connected buffer, we prove an \(L^{-2}\) lower bound, including for a pure input with faithful reductions on every finite set. An exact tail coefficient for the bulk logarithmic generator is a separate result. None of these coefficients is asserted to equal the strip response.
\end{abstract}

\section{Noise on a single orbital}
Consider two orbitals in each cell of a square lattice. Couple one of them to a bath by the same weak beam splitter at every cell and discard the bath. At distinct cells the channel multiplies the old covariance on both sides by an onsite matrix, so exponential decay of the covariance is preserved. An entropy of a spatial restriction need not behave so simply. In a Chern band, some occupied Bloch lines coincide with the bath orbital and others with its orthogonal complement. Near a transverse coincidence, the noisy covariance, or its hole counterpart, has an eigenvalue that vanishes quadratically. We relate the stiffness of this zero to the information that survives conditioning on a wide buffer.

Take a real analytic rank-one orthogonal projector \(P\) on \(\BZ=(\RR/2\pi\mathbb Z)^2\), with its unit lattice spacing fixed. The input is the number-conserving pure quasifree state with symbol \(P\). With the Pauli matrices \(\sigma\), define
\[
 P=\tfrac12(\Id-n\cdot\sigma),\qquad
 g_{ij}=\tfrac14\partial_i n\cdot\partial_j n,\qquad |c|=|\deg n|.
\]
The channel chooses a constant rank-one projector \(W\), sets \(V=\Id-W\), and sends \(P\) to
\begin{equation}\label{eq:channel}
 N=A P A+p q W,\qquad A=V+\sqrt{1-p}\,W,\qquad 0<p,q<1 .
\end{equation}
Here \(q\) is the occupation of a fresh independent fermionic bath mode and \(p\) the squared beam-splitter amplitude. The symbol for holes is \(\Id-N=A(\Id-P)A+p(1-q)W\).
The state is still quasifree. For a finite set \(U\), write \(S(U)=\tr h(N_U)\), with \(N_U\) the principal restriction and \(h(x)=-x\log x-(1-x)\log(1-x)\). All information is in nats. The conditional mutual information (CMI) is \(I(A:C\mid B)=S(AB)+S(BC)-S(B)-S(ABC)\), using \(A,B,C\) also as region names when there is no risk of confusion.

Let \(e\) be a coordinate unit vector. Take three consecutive strips \(A,B,C\), each \(L\) sites wide along \(e\), on an infinite cylinder with periodic transverse circumference \(Y\). Write \(j_{W,e}(L;p,q)=\lim_{Y\to\infty} I(A:C\mid B)/Y\). At fixed \(L\) the transverse Fourier transform decomposes every finite-width restriction, so this limit is the normalized transverse integral of finite-matrix entropies, continuous even at eigenvalues 0 and 1. In particular, if \(T_n(k_\perp)\) is the covariance of \(n\) consecutive cells on one fiber, then
\[
 j_{W,e}(L;p,q)=\int_{-\pi}^{\pi}
 \left[2\tr h(T_{2L})-\tr h(T_L)-\tr h(T_{3L})\right]\frac{\dd k_\perp}{2\pi}.
\]
Here and below the transverse limit comes first.

Call \(W\) regular if \(W\) and \(V\) are regular values of \(P:\BZ\to\CC P^1\). An empty preimage is allowed. The zero sets \(Z_0=\{P=W\}\), \(Z_1=\{P=V\}\) are finite for a regular bath. Write
\begin{equation}\label{eq:alphas}
 q_0=q,\quad q_1=1-q,\qquad
 \alpha_i=\frac{p q_i}{1-p+p q_i},\qquad D_z=\alpha_i g(z)\quad(z\in Z_i).
\end{equation}
The relevant universal function and constant are
\begin{equation}\label{eq:kernel}
 \Phi(w)=-\log\!\left(1-\frac{1}{4\cosh^2\sqrt w}\right),\qquad
 \K(s)=\frac1\pi\int_0^\infty\sqrt v\,\Phi(s+v)\dd v,\qquad
 K=\K(0)=\frac{85\zeta(4)}{216\pi}.
\end{equation}

\begin{theorem}[Strip response]\label{th:main}
For a regular bath and \(e=e_x\) or \(e_y\), at fixed \(p,q\),
\begin{equation}\label{eq:nodebound}
 \liminf_{L\to\infty} L^3 j_{W,e}(L;p,q)
 \ \ge\ K\sum_{z\in Z_0\cup Z_1}
 \frac{(e^TD_z e)^2}{\sqrt{\det D_z}} .
\end{equation}
Nodes of the same type may have identical transverse momentum. Let \(\dd W\) be normalized area on the sphere of bath lines and define
\[
 \Alo_\perp(p,q)=\liminf_{L\to\infty}\frac{L^3}{2}
 \int\big(j_{W,e_x}(L;p,q)+j_{W,e_y}(L;p,q)\big)\dd W .
\]
If the oriented Jacobian of \(n\) is not identically zero, then
\begin{align}
 \Alo_\perp(p,q)&\ge
 \frac{K(\alpha_0+\alpha_1)}{2\pi}\int_{\BZ}(g_{xx}^2+g_{yy}^2)\dd^2 k
 \ \ge\ \frac{K(\alpha_0+\alpha_1)c^2}{4\pi},\label{eq:twocut}\\
 \liminf_{p\downarrow0}\frac{\Alo_\perp(p,q)}p
 &\ge \frac{85\zeta(4)}{864\pi^2}c^2 .\label{eq:chern}
\end{align}
The rank hypothesis holds if \(c\ne0\). The bath occupation \(q\) is fixed in the last limit.
\end{theorem}

Each bath orientation labels a different prepared output, not a sequence of channels on one output. The two cuts are physical lattice axes, not an integral over a continuous angle. Both distinctions affect the result. A trivial band can have accidental nodes. A positive tail for a single bath does not measure the Chern number.

\paragraph{The finite-section issue.}
For the Qi--Wu--Zhang Hamiltonian \cite{qwz}, in \eqref{eq:qwz}, with \(W=\diag(0,1)\) and \(-2<m<0\), two hole nodes lie on the transverse fiber \(k_y=\pi\). Individual slow waves can oscillate differently from cell to cell, even at the ends of the buffer. Moreover, eliminating the massive orbital from the bulk symbol and then restricting the scalar operator need not give the Schur complement of the restricted matrix. We keep the original two-component quadratic form with exact exterior data. Its minimum over the buffer gives a finite matrix of tested Schur energies. Distinct node carriers separate in this fixed-dimensional limit. Prescribing the massive component as well as the slow one then yields a two-boundary energy matrix whose full logarithmic determinant supplies \(\Phi\). A transverse momentum window of width \(O(L^{-1})\) and an auxiliary mass window of width \(O(L^{-2})\) give the \(L^{-3}\) weight. The test bounds the physical determinant from below; it does not exclude contributions from other windows or untested directions.

Figure~\ref{fig:node-tests} shows the two holes on one fiber and the two exterior tests used at each node. The left and right test vectors belong to a single compression, not to two different states.

\begin{figure}[!htbp]\centering
\includegraphics[width=\linewidth]{figures/01-node-tests.pdf}
\caption{\textbf{From nodes to boundary data.}
(a) Particle and hole nodes for \(W=\diag(0,1)\) in the Qi--Wu--Zhang model at \(m=-0.8\). The dashed fiber at \(k_y=\pi\) passes through two distinct hole nodes; opposite edges of the square are identified.
(b) The two real, gauged slow envelopes in the continuum strip test, shown at \(\kappa=1\). The exterior values in \(A,C\) are prescribed; the shaded interval \(B\) contains their minimizing continuations. The actual finite-section tests also prescribe the exterior massive component, not shown.}\label{fig:node-tests}
\end{figure}

\paragraph{Related results.}
Newsom and Levin showed that weak local noise can produce algebraic CMI for inputs with a rank-deficient finite reduction \cite{newsom}. For three equal intervals in their solvable chain, Eqs.~(15)--(16) give the coefficient \(11\gamma\zeta(3)/36\) for a node of stiffness \(\gamma\): this is the one-dimensional, zero-transverse-offset coefficient of our strip test, not the integrated strip bound. They left open the case in which every finite input reduction has full rank. For an analytic two-band projector of nonzero Chern number, local faithfulness itself follows from the rank-one argument of Dubail and Read \cite[Sec.~III]{dubail}: a nonzero finite-support vector in either band would give rational projective coordinates for a nontrivial analytic line. Section~\ref{sec:faithful} gives a direct check for the pure Qi--Wu--Zhang input and proves a CMI lower bound for a fixed-shape planar shield after noise. It does not treat general locally faithful inputs or finite-temperature Gibbs states.

Orbital-partition poles were studied by Legner and Neupert \cite{legner}. Kohmoto related wave-function zeros to Hall topology \cite{kohmoto}; Huang and Balatsky's relative-Chern node count \cite[Theorem~1]{huang} gives both transverse counts for a moving bath by taking the reference line and its complement. At a zero of the overlap with a constant normalized probe in two bands, half the Hessian of the squared overlap is the quantum metric \cite[Supplement S6, Eq.~(S120)]{hwang}. Equation~\eqref{eq:alphas} uses this identity with the particle and hole prefactors of the channel. The quantum-volume inequality entering \eqref{eq:twocut} is standard \cite[Eq.~(8)]{ozawa}. A Chern-squared bound is known for the fourth-order static structure factor \cite[Eqs.~(24)--(26)]{onishi}, a different observable from spatial CMI. Kruchkov and Ryu studied spatial entanglement entropy \cite{kruchkov}; Zanoci and Swingle studied conditional information in a Chern insulator coupled to boundary leads \cite{zanoci}. Here the channel acts once in every cell of the bulk.

\section{Endpoints and a test of restricted matrices}\label{sec:schur}
Put \(s=\tr(WP)\). In the \(W,V\) basis the diagonal entries of \(P\) are \(s,1-s\) and its squared off-diagonal modulus is \(s(1-s)\). Directly,
\[
 \det N=pq(1-s),\quad \tr N=1+pq-ps,\quad
 \det(\Id-N)=p(1-q)s.
\]
At a zero of either branch the other eigenvalue is \(1-p+p q_i\), and the null orbital is \(V\). At a particle node \(1-s=\xi^T g(z)\xi+O(|\xi|^3)\) for \(k=z+\xi\). This follows by expanding \((1-n(z)\cdot n(z+\xi))/2\). The same expansion holds for \(s\) at a hole node. Dividing the determinants by the respective nonzero eigenvalues gives the quadratic Taylor coefficient (half the Hessian) \(D_z\) in \eqref{eq:alphas}. These are zeros at occupation 0 or 1, not closings of a purity gap at \(1/2\). Sard's theorem makes almost every bath regular. The signed regular-preimage count gives at least \(|c|\) nodes of each type for every regular bath.

For \(Q>0\) on the three finite regions define
\[
 \DD(Q)=\log\det Q_{AB}+\log\det Q_{BC}
            -\log\det Q_B-\log\det Q_{ABC}.
\]
Eliminate the buffer to obtain \(S=Q/Q_B=\left(\begin{smallmatrix} X&Z\\Z^*&Y\end{smallmatrix}\right)\) on \(A,C\). At this stage \(Q\) is a finite spatial restriction. In particular \(Z=Q_{AC}^{\rm off}-Q_{AB}^{\rm off}Q_B^{-1}Q_{BC}^{\rm off}\), where the superscript denotes a rectangular off-diagonal block. Equivalently, for exterior data \(b=(b_A,b_C)\),
\begin{equation}\label{eq:min}
 b^*S b=\min_{v|_{A\cup C}=b}v^*Qv .
\end{equation}
For block-supported full-column-rank tests \(F_A,F_C\), let \(F=F_A\oplus F_C\), \(S_F=F^*SF\) and let \(X_F,Y_F\) denote its two diagonal blocks.
Negari, Zou and Hsieh gave the restricted particle/hole integral and buffer elimination \cite[Supplement SII.1, Eqs.~(S9)--(S12)]{negari}. For a positive tripartite matrix, log-determinant CMI also equals the log-determinant mutual information of the exterior blocks of its full inverse \cite[Theorem~1, Eq.~(29)]{lami}. Below we compress the Schur complement to exterior test columns; the multivalley limit concerns this actual spatial restriction.
\begin{lemma}\label{lem:pos}
Writing \(M_0=N,\ M_1=\Id-N\), one has
\begin{align}
 I(A:C\mid B)&=\int_0^\infty\sum_{i=0}^1\DD(t\Id+(M_i)_{ABC})\dd t,\label{eq:ent}\\
 \DD(Q)&\ge \log\det X_F+\log\det Y_F-\log\det S_F\ge0 .\label{eq:comp}
\end{align}
\end{lemma}
\begin{proof}
Integration of \(\log(t+x)\) from zero to \(T\) gives
\((T+x)\log(T+x)-(T+x)-x\log x+x\). The dimension and trace terms cancel in the four-region combination. Taking \(T\to\infty\) gives first the contribution of \(-x\log x\), also at \(x=0\) by continuity, then \eqref{eq:ent} by adding the hole contribution. Block determinants give \(\DD(Q)=-\log\det(\Id-R^*R)\) for \(R=X^{-1/2}ZY^{-1/2}\), a strict contraction. The corresponding normalized cross block of \(S_F\) is \(U^*RT\), with \(U=X^{1/2}F_AX_F^{-1/2}\) and \(T=Y^{1/2}F_CY_F^{-1/2}\) isometries. Each singular value is bounded by the corresponding one of \(R\). Sum the increasing function \(-\log(1-s^2)\) to obtain \eqref{eq:comp}. No test represents a measurement on the fermions.
\end{proof}

\section{The constrained limit at several nodes}\label{sec:limit}
Fix one branch \(M=M_i\). In the ordered basis \(V,W\) write
\[
 M(k)=\begin{pmatrix}a(k)&\overline{b(k)}\\ b(k)&r(k)\end{pmatrix},\qquad
 r(k)\ge p q_i,\qquad \tau(k)=a(k)-|b(k)|^2/r(k).
\]
The identity \(\tau=\det M/r\) is used only on the full Fourier space. At a regular zero \(z\) there are a real symmetric matrix \(H_z\), a complex row \(\ell_z\), and \(r_z=r(z)>0\) such that
\begin{align}
 a(z+\xi)&=\xi^TH_z\xi+O(|\xi|^3),&
 b(z+\xi)&=\ell_z\xi+O(|\xi|^2),\nonumber\\
 \tau(z+\xi)&=\xi^TD_z\xi+O(|\xi|^3),&
 D_z&=H_z-r_z^{-1}\operatorname{Re}(\ell_z^*\ell_z).\label{eq:jet}
\end{align}
The last expression agrees with the endpoint eigenvalue expansion because the nonzero eigenvalue and \(r\) coincide at the node. For a finite nonempty branch zero set \(Z\), let \(\rho(k)=\mathrm{dist}(k,Z)^2\) on the torus. Compactness, \eqref{eq:jet}, and \(|b|/r\le C\sqrt\rho\) give a global comparison of forms
\begin{equation}\label{eq:coer}
 c_1\diag(\rho,1)\le M\le c_2\diag(\rho,1).
\end{equation}
Indeed the form is \(\tau|f|^2+r|h+(b/r)f|^2\), with \(\tau\) comparable to \(\rho\). No compression of this completion of the square is asserted.

We give the strip proof with \(e=e_x\). Fix \(y_0\) for which this branch has nodes \(z=(\theta_z,y_0)\), including \emph{all} nodes of that branch on this fiber. Fix a transverse offset \(v\in\RR\), a mass \(u>0\), and set \(k_y=y_0+v/L\), \(t=u/L^2\). With \(\rho_x\) squared distance from the set of distinct \(\theta_z\), the fiber form \(M(k_x,k_y)+t\Id\) lies between two positive multiples of \(\diag(\rho_x+L^{-2},1)\) for large \(L\). This follows from \eqref{eq:coer} in fixed neighborhoods of the group, and a positive lower bound away from them. The constants can depend on \(p,q,W,u,v\).

Here is a joint notation for the fiber problem and for the two-dimensional region needed below. In dimension \(d=1\) take \(\Omega=(0,3)\) with subintervals \(A=(0,1), B=(1,2), C=(2,3)\). Set \(k_z'=\theta_z\), and \(\mathcal P f=(-i\partial_x f,vf)^T\). In \(d=2\) take bounded nested smooth domains \(U_1\Subset U_2\Subset\Omega\), with \(A=U_1,\ B=U_2\setminus\overline U_1,\ C=\Omega\setminus\overline U_2\); the same proof applies to aligned nested rectangles. Set \(k_z'=z,\ \mathcal P f=-i\grad f\), and take all nodes of the branch. Sample on cells centered at \(x_j=(j+\mathbf{1}/2)/L\), with a fixed assignment of interface cells if a center lies on a boundary. Regions are sampled by membership of their centers. All fields are zero outside \(\Omega_L\).

On \(A_L\cup C_L\) the two components of the test data are prescribed as
\begin{equation}\label{eq:samp}
 L^{-d/2}\sum_z e^{i k'_z\cdot j} f_z(x_j),\qquad
 L^{-d/2-1}\sum_z e^{i k'_z\cdot j} h_z(x_j).
\end{equation}
We use exterior \(f_z\) with a fixed compactly supported, globally Lipschitz, piecewise smooth extension of zero outer trace, and exterior \(h_z\) with a bounded piecewise smooth extension. These are sufficient for every test used below. Interfaces are finite unions of smooth faces. The continuum minimization ranges over \(f_z\in H^1_0(\Omega)\), \(h_z\in L^2(\Omega)\) with those exterior values almost everywhere. The high field has no trace constraint.

\begin{lemma}[Minimum with exterior data held fixed]\label{lem:min}
For the samples \eqref{eq:samp}, the minimum of the scaled form \(L^2\langle b,(M_{\Omega_L}+t\Id)b\rangle\), over both components in \(B_L\), converges to the minimum of
\begin{equation}\label{eq:continuum}
 \sum_z\int_\Omega
 \left[(\mathcal P f_z)^*H_z\mathcal P f_z+u|f_z|^2+
   2\operatorname{Re}(\overline{h_z}\ell_z\mathcal P f_z)+r_z|h_z|^2\right]\dd x .
\end{equation}
In dimension one \(M_{\Omega_L}\) denotes the actual restriction of the fiber symbol at \(y_0+v/L\). In dimension two it is the actual plane restriction.
\end{lemma}
\begin{proof}
We detail both compactness and recovery since a boundary constraint imposed on each valley in advance could give the wrong answer.

\emph{Compactness.} Denote the low and high sequences by \(b_l,b_h\). Extend by zero before Fourier transformation. We use the convention \(\widehat b(k)=\sum_j b(j)e^{-ik\cdot j}\), with measure \(\dd^d k/(2\pi)^d\). For energy bounded independently of \(L\), coercivity gives bounded \(\|b_l\|_2\), \(L\|b_h\|_2\) and \(L^2\int\mathrm{dist}(k,\{k_z'\})^2|\widehat b_l|^2\dd^d k\). Choose smooth cutoffs supported near the individual \(k_z'\), with disjoint supports and value one on smaller neighborhoods. Demodulate the filtered components by \(e^{-ik_z'\cdot j}\), multiplying by \(L^{d/2}\) and \(L^{d/2+1}\) for cell interpolation. The discrete forward gradient of the first interpolation is bounded in the discrete \(L^2\) norm: its Fourier multiplier has modulus \(L|e^{i(k_a-k'_{z,a})}-1|\) in coordinate \(a\). Piecewise linear interpolation on a fixed triangulation therefore has bounded \(H^1(\RR^d)\) norm and differs from the cellwise interpolation by \(O(L^{-1})\) in \(L^2\). The high cell interpolations are bounded in \(L^2\). Extract weak limits \(f_z,h_z\), with strong local \(L^2\) convergence for the low envelopes. Low mass outside the cutoff neighborhoods is \(O(L^{-1})\) in norm.

\emph{Recovering the exterior values.} Test a demodulated sequence against samples of a smooth function supported strictly inside \(A,C\), or outside \(\overline\Omega\). In this pairing the cutoff may be removed at cost \(o(1)\): after remodulation the sampled smooth test has Fourier norm \(O(L^{-m})\) outside the smaller neighborhood for each \(m\), by summation by parts. On an exterior region the original sequence is known. The matching carrier gives the prescribed profile by Riemann sums. For a different carrier, at least one coordinate of its momentum difference is nonzero modulo \(2\pi\); summation by parts, or smooth approximation of the integrable test, makes the pairing vanish. The same argument works for the scaled high field because \(L\|b_h\|_2\) is bounded. Thus each low envelope is a global \(H^1\) function, zero off \(\overline\Omega\) with the specified values on the interiors. The Lipschitz boundaries give zero outer trace and matching internal traces. Valley mixing at the microscopic boundary cannot release these constraints. Each high limit has only the required almost-everywhere values.

\emph{Lower bound.} In Plancherel coordinates near \(k_z'\), write \(k=k_z'+\eta/L\) and conjugate \(L^2(M+t\Id)\) by \(\diag(1,L^{-1})\). On \(|\eta|\le R\) the positive multipliers converge uniformly to
\[
 \begin{pmatrix}\xi^TH_z\xi+u&\overline{\ell_z\xi}\\
                 \ell_z\xi&r_z\end{pmatrix},
 \qquad \xi=(\eta,v)\ \ (d=1),\quad \xi=\eta\ \ (d=2).
\]
The Fourier envelopes here are \(L^{-d/2}\widehat b_l(k)\) and \(L^{1-d/2}\widehat b_h(k)\). On each fixed rescaled window they converge weakly to \(\widehat f_z(\eta),\widehat h_z(\eta)\), respectively. Indeed the cutoff equals one there for large \(L\), and the Fourier transform of cell interpolation differs only by the cell-average factor and midpoint phase, both uniformly tending to one. Uniform convergence applies also to the positive square roots. Weak lower semicontinuity on each window bounds the liminf below by the corresponding continuum energy there. The rest of the \emph{original matrix} energy is nonnegative. First take the liminf with fixed disjoint windows, then let \(R\to\infty\). Plancherel gives \eqref{eq:continuum}. This does not drop an indefinite mixed term on its own.

\emph{Recovery.} Write an admissible \(f_z=f_{z,0}+w_z\), using the fixed exterior extension. The difference, zero on both sides of the buffer, belongs to \(H^1_0(B)\) there, by the trace characterization. Approximate \(w_z\) by smooth compactly supported functions of \(B\) and do likewise in \(L^2(B)\) for the free part of \(h_z\). For each fixed approximation, sample and sum the modulated fields on the entire lattice using \eqref{eq:samp}; the exterior samples are exactly the prescribed ones. For a single low envelope its cell samples and their first scaled differences converge strongly in \(L^2\) to the function and its derivatives. Away from interfaces this is the ordinary difference quotient. The interface cells have vanishing total volume, with bounded differences because the extension is globally Lipschitz. For a high envelope cell samples converge strongly in \(L^2\) even across jumps. In Fourier variables these facts give tightness of the mass, and of the scaled first-difference energy, on rescaled bounded windows: weak convergence on such windows and convergence of the total norms to the continuum norms imply vanishing tails as the window radius increases. For one carrier the form is bounded by a constant times the low norm, its demodulated difference energy, and the high norm squared in the scaled variables. This follows from \eqref{eq:coer} since distance to the nearest node is at most distance to that carrier. The Taylor expansion therefore gives convergence of each single-carrier form by truncation to a fixed window. Mixed-carrier terms vanish by Cauchy--Schwarz in the positive Fourier form, since the fixed rescaled windows about distinct carriers eventually separate and the remaining energy of each carrier is small. Sending the approximation error to zero in \(H^1\oplus L^2\) gives the desired recovery sequence by a diagonal choice. This argument samples no arbitrary two-dimensional \(H^1\) representative.

The upper sequence gives a uniform energy bound for minimizers. The continuum form is coercive on zero-extended fields (equivalently, use its Fourier expression and uniform positivity of the quadratic stiffness), and \(u>0\). Weak compactness and the lower bound applied to minimizers give the reverse inequality for their minima. This proves the lemma.
\end{proof}

Choose the exterior high field to be \(h_z=-r_z^{-1}\ell_z\mathcal P f_z\). Minimizing \(h_z\) in \(B\) now completes the square over the \emph{whole} domain. The remaining derivative matrix has real symmetric part \(D_z\). Its imaginary antisymmetric part integrates to zero on global zero-extended envelopes: in Fourier variables the derivative pair is a real vector \(\xi\) times a scalar at each frequency. This cancellation need not hold separately on the three subregions. An exterior test with the high field set to zero instead would generally carry excess energy in \(A,C\).
For any finite family of these tests, polarization of the limits for all linear combinations in Lemma~\ref{lem:min} yields entrywise convergence of \(L^2 S_F\) to the matrix of the corresponding constrained continuum energies. Nothing here gives convergence of a determinant whose dimension grows with \(L\).

\section{The harmonic strip witness}\label{sec:strip}
For one node and a cut normal to \(x\), put
\[
 a_z=(D_z)_{xx},\qquad \beta_z=(D_z)_{xy}/a_z,\qquad d_z=\det D_z/a_z .
\]
The corrected one-valley functional is
\[
 \int_0^3 \left[a_z|(-i\partial_x+\beta_z v)f|^2+
                      (u+d_z v^2)|f|^2\right]\dd x .
\]
Set \(f=e^{-i\beta_zvx}F\) and \(\kappa=\sqrt{(u+d_zv^2)/a_z}\).
For the left exterior datum take \(F=\sinh(\kappa x)/\sinh\kappa\) on \((0,1)\) and zero on \((2,3)\). For the right datum take zero on \((0,1)\) and \(F=\sinh(\kappa(3-x))/\sinh\kappa\) on \((2,3)\). These data have the extensions required above, including after gauging back and prescribing their high fields.

For endpoint values \(b_1,b_2\), the minimizing buffer solution of \(F''=\kappa^2F\) is
\[
 \frac{b_1\sinh(\kappa(2-x))+b_2\sinh(\kappa(x-1))}{\sinh\kappa}.
\]
Integration by parts evaluates its energy from the outward derivatives. The two exterior intervals each add \(a_z\kappa\coth\kappa\) to their respective diagonal. The full two-test minimum is therefore represented by
\[
 S_z=a_z\kappa
 \begin{pmatrix}2\coth\kappa&-\csch\kappa\\-\csch\kappa&2\coth\kappa\end{pmatrix}.
\]
The squared normalized cross block is \(1/(4\cosh^2\kappa)\), so that the compressed log-determinant ratio is \(\Phi(\kappa^2)\). Using just its quadratic lower estimate would lose part of the constant.

Perform this test for every node of the branch at \(y_0\) simultaneously. Lemma~\ref{lem:min} gives a direct sum of the \(S_z\) after the common \(L^2\) scaling. Each block is strictly positive, hence for large \(L\) the exterior tests have full column rank. The scale cancels in the determinant ratio. Equation~\eqref{eq:comp} gives
\[
 \liminf_{L\to\infty}\DD\big(M_{\Omega_L}(y_0+v/L)+u\Id/L^2\big)
 \ge \sum_{z:\,z_y=y_0}\Phi((u+d_zv^2)/a_z).
\]
Particle and hole branches are treated separately even when their transverse momenta agree. Within a branch choose disjoint fixed transverse neighborhoods around its distinct \(y_0\). Restrict integration in \eqref{eq:ent} to compact windows in the scaled \(u>0,v\in\RR\) coordinates. Positivity permits this restriction. Fatou's lemma bounds the scaled integral below by the sum of its continuum witnesses. Increasing the windows then uses monotone convergence, not a uniform estimate on the omitted tails. The physical Jacobian is \(L^{-3}\dd u\dd v/(2\pi)\). At one node the integrated coefficient is
\begin{equation}\label{eq:integral}
 \frac1{2\pi}\int_\RR\int_0^\infty\Phi((u+d_zv^2)/a_z)\dd u\dd v
 =\frac{a_z^2}{\pi\sqrt{\det D_z}}\int_0^\infty\sqrt w\,\Phi(w)\dd w .
\end{equation}
Indeed for fixed \(w=(u+d_zv^2)/a_z\) the allowed \(v\)-interval has length \(2\sqrt{a_z w/d_z}\).

With \(x=\sqrt w\), the kernel is \(2\log(1-e^{-4x})-\log(1-e^{-2x})-\log(1-e^{-6x})\). Expanding the three integrable logarithms separately gives \(\int_0^\infty x^2\log(1-e^{-b x})\dd x=-2\zeta(4)/b^3\). Thus \(\K(0)=4(2^{-3}+6^{-3}-2\cdot4^{-3})\zeta(4)/\pi\), as in \eqref{eq:kernel}. Summing the two branches proves \eqref{eq:nodebound}. Interchanging coordinates gives the other cut.

\paragraph{Averaging the physical cuts.}
Use \(|\operatorname{Jac}n|=4\sqrt{\det g}\). For one uniformly chosen target \(w\) on the sphere the area formula gives
\begin{equation}\label{eq:area}
 \int_{S^2}\sum_{n(z)=w}\frac{g_{ee}(z)^2}{\sqrt{\det g(z)}}
 \,\frac{\dd\Omega(w)}{4\pi}
 =\frac1\pi\int_{\{\det g>0\}} g_{ee}^2\dd^2 k
\end{equation}
with the sum taken on regular target values. If the analytic oriented Jacobian is not identically zero its zero set has area zero. Only under this qualification does the right side become the integral over the whole torus. The antipodal target has the same distribution. For finite \(L\) the strip CMI depends continuously on \(W\) and is nonnegative. Fatou over \(W\) allows the regular-value lower bound inside the finite-width average. Equation~\eqref{eq:area}, with weights \(\alpha_i\), proves the first inequality in \eqref{eq:twocut}. For the second use
\[
 g_{xx}^2+g_{yy}^2\ge2\det g,\qquad
 \int_{\BZ}\sqrt{\det g}\dd^2 k\ge\pi|c|,\qquad |\BZ|=4\pi^2 .
\]
The middle inequality follows by integrating the absolute rather than signed Jacobian. Cauchy--Schwarz gives \(\int\det g\ge c^2/4\). Taking \(p\downarrow0\) last gives \eqref{eq:chern} since \((\alpha_0+\alpha_1)/p\to1\). For a map of rank at most one everywhere the Chern floor alone reduces to the trivial zero inequality. The area formula does not in that case give the full-zone metric bound.

\section{What a second bath screens}\label{sec:screen}
After \eqref{eq:channel} thermalize \(V\) using the same occupation. At strength \(0\le\delta\le1\), the new covariance is
\[
 N^\delta=A_\delta N A_\delta+\delta q V,\qquad
 A_\delta=W+\sqrt{1-\delta}\,V.
\]
At fixed \(p,\delta>0\) the two branches are bounded below by \(q_i\min(p,\delta)\Id\). Hence neither endpoint remains. In contrast, a complementary strength going to zero on the buffer's energy scale changes the witness continuously.

\begin{theorem}[Lower screening curve]\label{th:screen}
Write \(j^\delta\) for the density measured on \(N^\delta\). For a regular bath and fixed \(\lambda\ge0\),
\begin{equation}\label{eq:mass}
 \liminf_{L\to\infty}L^3 j^{\lambda/L^2}_{W,e}(L;p,q)\ge
 \sum_{i=0}^1\ \sum_{z\in Z_i}\frac{a_z^2}{\sqrt{\det D_z}}\,
 \K(\lambda q_i/a_z),\qquad a_z=e^TD_z e .
\end{equation}
For \(c\ne0\) and fixed \(0<q<1\), set
\[
 \underline\chi_\perp(\lambda)=
 \liminf_{p\downarrow0}\frac1p\liminf_{L\to\infty}\frac{L^3}{2}
 \int\sum_{e\in\{e_x,e_y\}}j^{\lambda p/L^2}_{W,e}(L;p,q)\dd W .
\]
Then
\begin{align}
 \underline\chi_\perp(\lambda)
 &\ge \frac1{2\pi}\int_{\BZ}\big[F_\lambda(g_{xx})+
                                  F_\lambda(g_{yy})\big]\dd^2 k
 \ \ge\ \frac{c^2}{4\pi}\K(4\pi\lambda/|c|)>0,\label{eq:curve}\\
 &\hspace{1.2cm} F_\lambda(x)=x^2\K(\lambda/x)\quad(x>0),\qquad F_\lambda(0)=0.\nonumber
\end{align}
\end{theorem}
\begin{proof}
In the \(V,W\) basis the low entry for branch \(i\) becomes \((1-\delta)a+\delta q_i\), the mixed entry \(\sqrt{1-\delta}\,b\), and the high entry stays \(r\). With \(\delta=\lambda/L^2\), the rescaling in Lemma~\ref{lem:min} adds just \(\lambda q_i\) to the slow mass \(u\). For sufficiently large \(L\) the diagonal congruence preserves the coercive comparison uniformly in \(L\), and the extra mass satisfies the upper comparison because \(u>0\) is fixed. Thus the same recovery and lower-bound proof applies. Replace \(u\) by \(u+\lambda q_i\) in \eqref{eq:integral}; the \(v\)-interval then has length \(2\sqrt{(a_z w-\lambda q_i)/d_z}\) above the threshold. This proves \eqref{eq:mass}.

For the scaled strength \(\lambda p/L^2\), apply Fatou in \(W\) and the area formula as before. Dividing by \(p\) leaves, for each \(e,i\), the metric factor
\[
 \frac{\alpha_i}{p}g_{ee}^2
 \K\!\left(\frac{\lambda p q_i}{\alpha_i g_{ee}}\right).
\]
The integrand is dominated by a constant times \(g_{ee}^2K\) near \(p=0\); vanishing \(g_{ee}\) contributes zero. Since \(\alpha_i/p\to q_i\), the two terms add to \(F_\lambda(g_{ee})\). Dominated convergence is applied to the geometric lower bound only.

For completeness, \(\K\) is positive, decreasing and convex. For \(u=\sqrt w\), set \(t=\tanh u\) and \(b(w)=\sech^2u\). One has \(b'<0\) and
\[
 b''(w)=\frac{b(w)}{2u^3}\big(t-u\sech^2u+2u t^2\big)\ge0 .
\]
Indeed \(t-u\sech^2u\) starts at zero and its derivative is \(2u\sech^2u\tanh u\). Composition with the increasing convex function \(-\log(1-b/4)\) proves convexity of \(\Phi\); integration in \eqref{eq:kernel} preserves it. Derivatives under that integral are justified by smoothness at zero and decay in \(\sqrt w\). For \(s=\lambda/x\),
\[
 F_\lambda'(x)=x(2\K-s\K')>0,\qquad
 F_\lambda''(x)=2\K-2s\K'+s^2\K''>0 .
\]
For area \(A_0=4\pi^2\), the mean of the two metric components is
\(\int\tr g/(2A_0)\ge\pi|c|/A_0\), by \(\tr g\ge2\sqrt{\det g}\). Jensen's inequality over the zone and the two components proves the second bound in \eqref{eq:curve}. No claim about the \(L\to\infty\) asymptotics at a fixed nonzero \(\delta\) follows from the finite-\(\lambda\) lower curve.
\end{proof}

Figure~\ref{fig:bounds} compares the metric and Chern estimates in \eqref{eq:curve}. They can differ appreciably even for the same band.

\begin{figure}[!htbp]\centering
\includegraphics[width=\linewidth]{figures/02-screening-bounds.pdf}
\caption{\textbf{Two lower bounds, not two response measurements.} For the Qi--Wu--Zhang band at \(m=-0.8\), each row pairs the Chern floor at \(|c|=1\) with the larger metric functional from \eqref{eq:curve} (\(128^2\) midpoint mesh for the zone integral). The horizontal axis is logarithmic. The complementary bath strength is \(\lambda p/L^2\), with \(L\to\infty\) before \(p\downarrow0\).}\label{fig:bounds}
\end{figure}

Two checks on the scalar kernel help distinguish a screened lower witness from a fixed-noise asymptotic. Tonelli gives \(\int_0^\infty\K(s)\dd s=(2/3\pi)\int_0^\infty w^{3/2}\Phi(w)\dd w\). Expanding the three logarithms used in Section~\ref{sec:strip} now gives \(3661\zeta(6)/(3888\pi)\). Also \(\Phi(w)\sim e^{-2\sqrt w}\). In the defining integral set \(\sqrt{s+v}=\sqrt s+y\), so that \(v=2\sqrt s\,y+y^2\). After division by \(s^{3/4}e^{-2\sqrt s}\), dominated convergence gives \(\K(s)\sim s^{3/4}e^{-2\sqrt s}/(2\sqrt\pi)\). The exponential here belongs to the scalar lower curve; it is not an asymptotic equivalence for the lattice CMI.

\FloatBarrier
\section{A shielded interior in the plane}\label{sec:plane}
Let \(A,B,C\) be the nested regions of Section~\ref{sec:limit} in the plane. Require \(B\) connected and the inner and outer interfaces nonempty. Let \(I_L\) be the CMI of their finite dilates. A strip calculation alone does not suffice here: information at the open sides of a strip could have a different origin.

\begin{samepage}
\begin{theorem}\label{th:plane}
For any regular bath with an endpoint \(z\in Z_i\),
\[
 \liminf_{L\to\infty} L^2 I_L \ \ge\ \alpha_i\kappa_{g(z),\Omega}>0 ,
\]
where the shape constant defined below uses the nested regions and their chosen exterior test. This includes smooth nested domains and aligned nested rectangles as above. In particular every regular bath on a nonzero-Chern band qualifies.
\end{theorem}
\end{samepage}
\begin{proof}
On the selected node prescribe a real low test equal to 1 in \(A\) and zero in \(C\); prescribe a second test zero in \(A\) and equal in \(C\) to a smooth function that is 1 near its inner boundary and 0 near the outer wall. Use the high corrector already derived on each exterior. Every other valley has zero exterior data and hence zero limiting minimizer. For a general constant \(G>0\), define
\[
 E_{G,s}(f)=\int_\Omega[\grad f^*G\grad f+s|f|^2]\dd x .
\]
Let \(x(s),y(s),z(s)\) be the two diagonal and mixed entries of its two-test constrained energy, with the above real profiles and minimization over \(B\). They are continuous in \(s>0\) by the coercive Dirichlet problem (or its resolvent identity). The matrix is positive definite because an exterior combination of zero energy must vanish on both prescribed regions. On \(B\) the respective minimizers solve \(-\operatorname{div}(G\grad f)+sf=0\) with inner/outer data \((1,0)\) and \((0,1)\). To show \(z(s)<0\) without assuming a classical flux at corners, call the real minimizers \(f_a,f_c\) and choose the outer profile nonnegative. By linearity \(f_\pm=f_a\pm f_c\) minimize for the sum and difference data. The competitor \(|f_-|\) has the exterior data of \(f_+\) and energy \(E_{G,s}(f_-)\), because the two real exterior profiles have disjoint supports. Thus \(E_{G,s}(f_+)\le E_{G,s}(f_-)\). Equality would give \(f_+=|f_-|\) by strict convexity. But \(f_+>0\) inside the connected buffer by the strong maximum principle. The opposite traces of \(f_-\) on the two interfaces force both signs in the buffer and hence an interior zero by interior continuity. This rules out equality. The difference of the two energies is \(4z(s)<0\). The argument also applies to rectangles and uses no boundary-point estimate.

Take \(G=g(z)\), use the symbol mass \(t=\alpha_i s/L^2\), and apply Lemma~\ref{lem:min}. The common scale \(\alpha_i\) cancels from the ratio. Equations~\eqref{eq:ent} and \eqref{eq:comp}, restricted to \(1\le s\le2\) for branch \(i\), and Fatou give the assertion with
\[
 \kappa_{G,\Omega}=\int_1^2-\log\!\left(1-\frac{z(s)^2}{x(s)y(s)}\right)\dd s>0 .
\]
The notation suppresses the exterior profile. This single-node test is sufficient; compressions for several nodes can also be taken simultaneously.
\end{proof}

\subsection{A locally faithful input and an explicit annulus}\label{sec:faithful}
Consider the occupied band of
\begin{equation}\label{eq:qwz}
 h_0(k)=\sin k_x\,\sigma_x+\sin k_y\,\sigma_y+
                (m+\cos k_x+\cos k_y)\sigma_z,\qquad -2<m<0 .
\end{equation}
Writing its vector of coefficients as \(d(k)\), take \(n=d/|d|\). The north pole has a single regular preimage \(k=0\), so \(|c|=1\); the other three axial momenta map to the south pole, also regularly. The model is gapped. Although its input is globally pure, every finite reduction is faithful. To see this, set \(z=e^{ik_x},w=e^{ik_y}\); the squared dispersion is
\[
 |d|^2=m^2+2+2m(\cos k_x+\cos k_y)+2\cos k_x\cos k_y .
\]
In \(\CC(w)(z)\) the coefficient of \(z^{-1}\) is \(m+(w+w^{-1})/2\), not identically zero. Its valuation at zero is therefore odd, which a rational square cannot have. A finite-support vector in either band would give a Laurent polynomial vector \(v\ne0\) with \(h_0 v=\pm|d| v\). Taking a nonzero component and squaring would make \(|d|^2\) a square of a rational function, a contradiction. A vector in the kernel of a finite restriction of \(P\) or \(\Id-P\) would extend by zero to such a vector, by positivity. Thus both restricted contractions are positive definite. Onsite congruence by the invertible \(A\) preserves this property for the corresponding output reductions. The mode occupations therefore lie strictly between zero and one on each finite set. This gives a faithful local density matrix, not a spectral gap uniform in the size of the set.

The unperturbed shielded CMI is exponentially small up to polynomial factors. Here is one finite-volume justification. On large periodic tori use the sampled pure band state and enlarge \(C_L\) to the whole exterior of \(A_LB_L\). Monotonicity under discarding part of the exterior bounds the original CMI by this larger one, which equals \(I(A_L:\text{exterior})\) by purity. For two positive covariance contractions \(X,Y\) whose difference has rank at most \(r\) and trace norm \(\epsilon\le r\), the eigenvalue counting-function difference is bounded in absolute value by \(r\) by interlacing. Its absolute integral is at most \(\epsilon\) by the trace-norm eigenvalue bound. Integrating against \(|h'|\), whose largest values occur at the two endpoints, gives
\[
 |\tr h(X)-\tr h(Y)|\le 2r h(\epsilon/(2r)).
\]
Apply this to the joint covariance of \(A_L\) and the exterior and the block-diagonal matrix with the same marginals. The rank difference is at most twice the number of orbitals in \(A_L\). The off-diagonal trace norm is at most the sum of the moduli of its matrix elements; exponential decay and the positive buffer thickness times \(L\) bound that sum by a polynomial in \(L\) times \(e^{-b L}\), uniformly on tori sufficiently large relative to the regions (the kernel on the torus is the periodized plane kernel). The entropy bound has the same property with a possibly smaller \(b>0\). Take the infinite-volume limit on the original fixed finite regions first. Thus the algebraic lower tail after \eqref{eq:channel} does not require an initially nonfaithful local density matrix or long-range ordinary covariance.

For the node at zero, \(g(0)=\Id/[4(m+2)^2]\). Choose the aligned bath selecting this particle node; the orthogonal bath instead selects its hole node. Define \(\kappa^{(2)}_\Omega=\int_1^2 z(s)^2/(x(s)y(s))\dd s\) for \(G=\Id\), using the same shape in the two experiments. Rescale the entire mass by \(\gamma_i=\alpha_i/[4(m+2)^2]\). Since \(-\log(1-r)\ge r\), each of the two independent outputs has \(\liminf L^2 I_L^{(i)}\ge\gamma_i\kappa^{(2)}_\Omega\). At fixed \(q\) the conclusion is the one-sided estimate
\[
 \liminf_{p\downarrow0}\frac1p\liminf_{L\to\infty}
 \frac{L^2}{2}\big(I_L^{(0)}+I_L^{(1)}\big)
 \ge \frac{\kappa^{(2)}_\Omega}{8(m+2)^2}.
\] These are two \emph{bath} choices in one plane geometry, not the two spatial cuts of Theorem~\ref{th:main}.

For concentric circular radii \(1,2,3\), one can bound this shape constant without numerical estimates. In the outer annulus choose \(d(r)=1-3(r-2)^2+2(r-2)^3\), equal to 1 at \(r=2\), zero at \(r=3\). Put \(v=\sqrt s\), \(J(r)=I_0(vr),\,H(r)=K_0(vr)\), the two modified Bessel solutions, and \(\Delta=J(2)H(1)-H(2)J(1)\). The buffer minimizers are
\[
 f_a=(J(2)H-H(2)J)/\Delta,\qquad
 f_c=(H(1)J-J(1)H)/\Delta .
\]
Their boundary values and the modified Bessel Wronskian \cite{dlmf} give
\[
 z=-2\pi/\Delta,\quad x=\pi s-2\pi f_a'(1),\quad
 y=4\pi f_c'(2)+2\pi\int_2^3r[(d')^2+sd^2]\dd r .
\]
The integral representations give \(\Delta\le e^{2\sqrt2-1}\sqrt{\pi/2}\) on \(1\le s\le2\): use \(I_0(x)\le e^x\) and \(K_0(1)\le\int_0^\infty e^{-1-t^2/2}\dd t\). Linear buffer trials \(2-r,r-1\), with \(\int_2^3r(d')^2\dd r=3\) and \(\int_2^3rd^2\dd r=29/35\), give \(x\le20\pi/3,\ y\le1538\pi/105\). Consequently
\[
 \kappa^{(2)}_\Omega\ge\frac{63}{769\pi}e^{\,2-4\sqrt2}>0 .
\]
The circular profile need only have the specified traces, rather than being constant near the boundaries; it has the required piecewise smooth extensions. This shape estimate does not claim a sharp coefficient for the plane CMI.

\section{A separate bulk observable}\label{sec:bulk}
There is one quantity for which a full leading coefficient follows from the bulk symbol alone. It distinguishes the singularity of an effective generator from the information in a spatial restriction. At regular nodes the matrix multiplier
\(H=\log(\Id-N)-\log N\) is locally square integrable. Let \(H(r)=\int_{\BZ} e^{-ik\cdot r}H(k)\dd^2k/(2\pi)^2\). This is the logarithmic generator on the infinite lattice, not the logarithm of a reduced density operator.

\begin{prop}[Squared bulk tail]\label{pr:bulk}
For a regular constant bath,
\begin{align}
 \mathcal M_W:=\lim_{R\to\infty} R^2\sum_{|r|\ge R}\|H(r)\|_F^2
 &=\frac1{2\pi}\sum_z\frac{\tr g(z)}{\sqrt{\det g(z)}}\ge\frac{2|c|}{\pi}.
 \label{eq:bulk}\\[-1ex]
 \int\mathcal M_W\dd W&=\frac1{\pi^2}\int_{\BZ}\tr g\dd^2 k
 \quad\text{if the Jacobian is not identically zero.}\nonumber
\end{align}
\end{prop}
\begin{proof}
At \(z\in Z_i\) the singular part is \(-\epsilon_z V\log(\xi^T D_z\xi)\), \(\epsilon_z=(-1)^i\). Indeed the spectral projection of the small eigenvalue is \(V+O(|\xi|)\), its eigenvalue is \(\xi^TD_z\xi+O(|\xi|^3)\), and the other eigenvalue at the node lies in \((0,1)\). On dyadic annuli \(|\xi|\asymp b\) the \(j\)-th derivative of the nonsmooth remainder is \(O(b^{1-j}(1+|\log b|))\), by Taylor expansion and positive definiteness; the smooth part may be localized separately. A smooth partition into annuli, direct integration for \(b<|r|^{-1}\), and four integrations by parts for \(b\ge |r|^{-1}\) bound its Fourier transform by \(O(|r|^{-3}(1+\log|r|))\), uniformly in direction.

The transform of \(-\log(\xi^T D\xi)\), away from the origin in position space, is \(1/[\pi\sqrt{\det D}(r^TD^{-1}r)]\). For \(D=\Id\), represent \(|\xi|^{-2\nu}\) by the Mellin integral of Gaussians for \(0<\nu<1\). Its transform is \(\Gamma(1-\nu)|r|^{2\nu-2}/[4^\nu\pi\Gamma(\nu)]\); differentiation at zero gives the stated transform off the contact term. A linear change of variables gives the general case. Inserting a smooth cutoff equal to 1 near the node alters no leading tail: derivatives of sufficiently high order of the removed smooth symbol are integrable at infinity, giving arbitrarily high inverse powers off the origin. Thus
\begin{equation}\label{eq:fourier}
 H(r)=\sum_z\frac{\epsilon_z e^{-iz\cdot r}V}{\pi\sqrt{\det D_z}\,(r^TD_z^{-1}r)}
       +o(|r|^{-2}).
\end{equation}
Write \(f_D(\omega)=[\pi\sqrt{\det D}\,\omega^TD^{-1}\omega]^{-1}\). In an eigenbasis of \(D\), differentiate the angular identity
\[
 \int_0^{2\pi}\frac{\dd\theta}{a\cos^2\theta+b\sin^2\theta}
 =\frac{2\pi}{\sqrt{ab}}
 \quad\text{to obtain}\quad
 \int_0^{2\pi} f_D^2\dd\theta=\frac{\tr D}{\pi\sqrt{\det D}}.
\] For a single node the rescaled lattice tail is a Riemann sum tending to \(\tfrac12\int f_D^2\); domination at radii beyond \(TR\) follows from the \(O(T^{-2})\) scaled tail. 

Distinct nodes differ in some coordinate by a nonzero phase modulo \(2\pi\). On a dyadic shell of radius \(R\), discrete summation by parts in that coordinate bounds their cross sum by \(O(R^{-3})\): the smooth weight changes by \(O(R^{-5})\) on \(O(R^2)\) interior edges, and jumps by \(O(R^{-4})\) on \(O(R)\) boundary edges. Summing shells makes these cross terms vanish at scale \(R^2\). The uniform remainder in \eqref{eq:fourier} does likewise. Positive scalars cancel from \(\tr D/\sqrt{\det D}\). There are at least \(2|c|\) nodes and each ratio is at least 2. Finally apply the area formula to \(\tr g/\sqrt{\det g}\) for each of the two antipodal target values, with the same rank qualification as in \eqref{eq:area}.
\end{proof}

By Parseval, the best mean-square approximation of \(H(k)\) by a Hermitian quadratic generator supported in \(|r|\le R\) has error \((\mathcal M_W+o(1))/R^2\), in squared Frobenius norm and normalized zone measure. Furthermore a positive \(\mathcal M_W\) forces divergent absolute coupling sum: the shell \(R\le |r|<2R\) carries \((3\mathcal M_W/4+o(1))/R^2\) in squared norm, but each coefficient is \(O(R^{-2})\). Each sufficiently large dyadic shell therefore carries absolute norm bounded below. Neither conclusion estimates the CMI, recovery error, or distance between states.

With a fixed complementary bath the logarithms are analytic in a complex neighborhood of the real torus by the uniform gap from both endpoints, so their Fourier coefficients decay exponentially. More precisely, the local crossover in \eqref{eq:fourier} multiplies the term for \(z\) by \(x_z K_1(x_z)\), where \(\rho_z^2=r^TD_z^{-1}r\) and \(x_z=\sqrt{\delta q_i}\,\rho_z\). This is an additive leading expansion with remainder \(o(|r|^{-2})\) as \(\delta\downarrow0,\,|r|\to\infty\) with \(\sqrt\delta\,|r|\) in a compact positive interval, not a relative asymptotic on rays where contributions cancel. To see it, the eigenvalue at the node is exactly \(\mu=\delta q_i\), and its local expansion is \(\mu+\xi^TD_z\xi+O(|\xi|^3+\delta|\xi|^2)\); the projection changes by \(O(|\xi|)\) uniformly for small \(\delta\). In the preceding annular estimate, on \(b\ge\sqrt\mu\) these remainders obey the same derivative bounds. On \(b\le\sqrt\mu\) the residual nonsmooth contribution is \(O(\mu^{3/2}(1+|\log\mu|))\) in the integral, after removing the regular part. The transform of \((\mu+\xi^TD\xi)^{-1}\), by the same Gaussian integral, is \(K_0(\sqrt\mu\,\rho)/(2\pi\sqrt{\det D})\). Integrate the mass derivative of the logarithm, matching \eqref{eq:fourier} at zero mass, to obtain the factor \(xK_1(x)\). This bulk calculation is independent of the finite-section inequality in Theorem~\ref{th:screen}.

\paragraph{Momentum-dependent bath lines.}
As a distinct extension of the \emph{bulk} result, replace \(W\) by an analytic projector \(E(k)\) of Chern number \(d\) in \eqref{eq:channel}. The determinant identities still hold pointwise. With transverse coincidences, the projections of the occupied line into \(E^\perp\) and \(E\) are sections of line bundles of degrees \(-d-c\) and \(d-c\), respectively. The signed sum of transverse zero indices of a complex line section is its first Chern number (compute transition windings on small circles about its zeros). Hence the numbers of occupation and hole nodes are at least \(|c+d|\) and \(|c-d|\). Near each transverse coincidence the squared overlap has a positive-definite quadratic jet by the nonsingular real derivative of the local complex section. Thus \eqref{eq:fourier} holds with its own stiffness \(D_z\) and the projector \(\Id-E(z)\) instead of \(V\). The diagonal term has the same norm and the distinct-carrier cross sums still vanish. It follows that
\[
 \mathcal M_E=\frac1{2\pi}\sum_z\frac{\tr D_z}{\sqrt{\det D_z}}
 \ge\frac{|c+d|+|c-d|}{\pi}.
\]
There is no fixed-bath metric averaging formula here. For example, with \eqref{eq:qwz} and \(E=U_\theta P U_\theta^*\), \(U_\theta=e^{-i\theta\sigma_z/2}\), \(0<\theta<\pi\), the overlap is \(1-4\sin^2(\theta/2)|P_{12}|^2\ge\cos^2(\theta/2)>0\). It reaches one at exactly the four axial momenta. Their transverse jets are isotropic (both transverse velocities have magnitude one there and the relative rotation is a plane similarity). All four are occupation nodes and \(\mathcal M_E=4/\pi\). This pointwise rank-one coupling can be dilated using a two-component bath and coupling \(\sqrt p\,E(k)\). It need not be a single trivial onsite bath orbital per cell. The strip and shielded-plane CMI theorems above concern constant \(W\), not this extension.

\section{Finite-width checks and limits of the result}\label{sec:numbers}
For \eqref{eq:qwz} take \(m=-0.8,\ W=\diag(0,1),\ p=0.3,\ q=1/2\). With \(y_0=\pi,v=0\), the two hole nodes have different quantum metrics but share a transverse fiber. Figure~\ref{fig:finite} compares a compressed log determinant at one rescaled mass with its full fiber counterpart, then shows the physical strip CMI integrated over all masses and transverse momenta. The lower coefficient for the latter is \(0.02360756818\). In this example the four stiffnesses are isotropic with diagonal entries \(\alpha/[4(m+2)^2]\), \(\alpha/(4m^2)\) twice, and \(\alpha/[4(m-2)^2]\), where \(\alpha=p/(2-p)\). Inserting these in \eqref{eq:nodebound} gives the stated lower coefficient without a fit.

At \(L=128\) the compressed and full fiber log ratios are \(0.36841577\) and \(0.37030074\). The continuum two-hole test gives \(0.37313784\). The archived scaled strip CMI per transverse site at that width is about \(0.02332\). Its transverse quadrature error estimate in these scaled units is \(9.6\times 10^{-7}\), excluding longitudinal discretization and eigensolver errors.

\begin{figure}[!htbp]\centering
\includegraphics[width=\linewidth]{figures/03-finite-sections.pdf}
\caption{\textbf{A single fiber and the entire state.} Aligned bath, \(m=-0.8,\ p=0.3,\ q=1/2\).
(a) The compressed and full log ratios use the same hole matrix at \(k_y=\pi\) and \(t=u/L^2\), with \(u=\min_{z_y=\pi}(D_z)_{xx}\) over the two hole nodes. The dashed value is the continuum \emph{test}, not a bound on finite-width data.
(b) The scaled strip CMI per transverse site, \(L^3 j_{W,e_x}\), includes both branches and all transverse fibers. Filled circles were reproduced by a separate run; the open circle uses the archived width-128 calculation. The dashed value bounds the \emph{liminf}, not each point. Neither panel gives an exact asymptotic for the full determinant or the strip CMI.}\label{fig:finite}
\end{figure}
\FloatBarrier

In the matrix calculation the Fourier coefficients of the noisy symbol were restricted to the three intervals, the buffer matrix was solved by Cholesky factorization, and the continuum profiles entered only as exterior columns. The full fiber comparison used the unrestricted four-log-determinant combination on the same finite matrices. Direct strip CMI calculations used the eigenvalues of the interval covariances and transverse momentum quadrature. On the occupation branch at \(L=256\), omitting the exterior high corrector reduces the compressed log ratio from \(0.110760\) to \(0.013337\). At \(p=0.003\), for the two-hole test with its mass rescaled to its new stiffness, the witness is only \(0.187078\) at \(L=128\) and \(0.330963\) at \(L=1024\). The theorem gives no speed of convergence uniform as \(p\downarrow0\).

As a test not reducible to two disconnected sublattices, replace the coefficient vector by
\[
 (\sin 2k_x+0.23\sin k_x,\ \sin k_y,\
             m+\cos 2k_x+\cos k_y+0.23\cos k_x).
\]
For the aligned bath the endpoint equations are \(\sin k_y=0\) and \(\sin k_x(2\cos k_x+0.23)=0\). At \(m=-0.8\) all eight solutions have nonzero third component \(d_3(k)\) and nonsingular transverse derivatives: at \(\cos k_x=-\epsilon/2\) the sum \(\cos 2k_x+\epsilon\cos k_x=-1\), and at \(k_x=0,\pi\) it equals \(1\pm\epsilon\), where \(\epsilon\) is the coefficient of the added harmonic. These evaluations hold throughout \(0\le\epsilon\le0.23\), proving gap preservation from the double cover at \(\epsilon=0\). With \(p=0.3,q=0.17,\ v=0.7,\ u=\min_z (D_z)_{xx}\) over the four-hole group at \(\pi\), its compressed value rises from \(0.572740\) at \(L=31\) to \(0.641509\) at \(L=256\), compared with the continuum witness \(0.652061\). The nearest-neighbor harmonic in \(k_x\) couples the two parity sectors. No root-completeness assertion for arbitrary numerical node searches is needed.

Finally, for \eqref{eq:qwz} with \(m=-0.8\), zone quadrature on a \(128^2\) midpoint mesh gives \(0.0393584\) for the geometric right side of \eqref{eq:curve} at \(\lambda=0\), compared with the Chern floor \(0.0107885\). At \(\lambda=1\) they are \(0.00551359\) and \(0.000159798\), respectively. These integrate metric lower bounds, not measurements of a susceptibility. 

Even very close finite-size agreement of a full strip coefficient with a scalar prediction cannot bound the directions discarded in \eqref{eq:comp}. A matching upper bound would require control over them and over the remaining integration windows. The formal angular average of \((e^Tge)^2\) is \([(\tr g)^2+2\tr(g^2)]/8\), not \((g_{xx}^2+g_{yy}^2)/2\). This continuum identity neither defines all such lattice cuts nor proves an exact angular response. We assume isolated regular nodes, fixed bath occupation, and the displayed order of limits throughout; no multiband, disordered, or interacting response is implied.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}